\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{booktabs}
\usepackage{url}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\papertitle}{The minimum diameter of nine planar points with pairwise distances at least one}
\newcommand{\authorname}{Hanchu Huang}
\newcommand{\authoremail}{\detokenize{hanchuhuang0804@gmail.com}}
\newcommand{\supplementlink}{}

\title{\papertitle}
\author{\authorname\\{\normalsize Independent Researcher}\\{\normalsize\authoremail}}
\date{4 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $D_n$ denote the minimum possible diameter of a set of $n$ points in the Euclidean plane whose pairwise distances are all at least $1$. We give a self-contained computer-assisted proof that
\[
D_9 = 2.569236979951405834635090054637\ldots,
\]
where $z = D_9^2$ is the unique root in $(6.600978659149820546666837740915,\; 6.600978659149820546666837740916)$ of the degree-$13$ irreducible polynomial
\[
P(z)=1-3z-8z^2+79z^3-181z^4-426z^5+2941z^6-5791z^7+5528z^8-2876z^9+795z^{10}-88z^{11}-4z^{12}+z^{13},
\]
and that the optimal nine-point configuration is unique up to Euclidean isometry. This settles the 2010 conjecture of Audet, Fournier, Hansen, and Messine. The unique extremal configuration has $7$ convex hull vertices, $2$ strict interior points, $11$ unit edges, $5$ diameter edges, and $0$ unit equilateral triangles. Consequently, $n=9$ is a certified finite counterexample to the presence of unit equilateral triangles in minimum-diameter point sets, showing that any threshold $n_0$ in Erd\H{o}s's problem on unit equilateral triangles in optimal configurations must satisfy $n_0 \ge 10$.

The global proof partitions the normalized configuration space into $15{,}873$ closed regions and closes all $27{,}132$ terminal leaves using exact integer interval arithmetic, exact nonnegative integer Farkas multipliers, and five exact local rigidity certificates. We also provide rigorously verified algebraic reconstructions for $10 \le n \le 20$ (refining trailing digits of the 2010 values for $n=17,18$), prove that any globally optimal configuration lying in a single unit triangular lattice must contain a unit equilateral triangle once $n \ge 179$, and note why exact attainment of $D_n$ is essential for the asymptotic problem.
\end{abstract}

\noindent\textbf{MSC 2020:} 52C10, 52C15, 52A40, 90C26.\\
\textbf{Keywords:} Minimum diameter, planar point sets, Erd\H{o}s problem 99, unit equilateral triangles, computer-assisted proof, Farkas certificates.

\section{Introduction and main results}

For an integer $n \ge 2$, let
\[
D_n = \inf \bigl\{\operatorname{diam}(S) : S \subset \R^2,\; |S| = n,\; \norm{p-q} \ge 1 \text{ for all distinct } p,q \in S\bigr\},
\]
where $\norm{\cdot}$ is the Euclidean norm and $\operatorname{diam}(S) = \max_{p,q\in S}\norm{p-q}$. By compactness, the infimum $D_n$ is always attained. Equivalently, $1/D_n$ is the maximum possible minimum pairwise distance among $n$ points in the plane of diameter at most $1$.

Exact values and optimal configurations for $n \le 7$ were established by Bateman and Erd\H{o}s~\cite{be}, and the case $n=8$ was settled by Bezdek and Fodor~\cite{bf}. For $n=9$, Dar\'oczy-Kiss~\cite{dk} constructed a configuration with seven convex hull vertices and two interior points achieving $D_9 < 2.5693$. Audet, Fournier, Hansen, and Messine~\cite{afhm} derived an explicit degree-$13$ polynomial for $D_9^2$ and conjectured that this configuration is globally optimal.

The structure of optimal configurations is also the subject of a problem of Erd\H{o}s~\cite{erdos} (Erd\H{o}s Problem \#99): must every $n$-point set attaining $D_n$ contain three points forming a unit equilateral triangle, provided $n$ is sufficiently large? For $n \le 8$, triangle-free optimal configurations exist for $n \in \{2,4,5,6,8\}$, whereas the unique optima for $n=3$ and $n=7$ contain $1$ and $6$ unit equilateral triangles, respectively.

Our main result settles both the global optimality and uniqueness of the nine-point configuration and determines its exact triangle count.

\begin{theorem}\label{thm:main9}
Let $P \in \Z[z]$ be the degree-$13$ polynomial
\begin{equation}\label{eq:polyP}
\begin{aligned}
P(z) &= 1 - 3z - 8z^2 + 79z^3 - 181z^4 - 426z^5 + 2941z^6 - 5791z^7 \\
     &\quad + 5528z^8 - 2876z^9 + 795z^{10} - 88z^{11} - 4z^{12} + z^{13}.
\end{aligned}
\end{equation}
Then $P$ is irreducible over $\Q$, has a unique real root $z^\ast$ in the interval
\[
(6.600978659149820546666837740915,\; 6.600978659149820546666837740916),
\]
and the minimum diameter of nine planar points with all pairwise distances at least $1$ is
\[
D_9 = \sqrt{z^\ast} = 2.56923697995140583463509005463711832539531320317159\ldots
\]
Up to Euclidean isometry (translation, rotation, reflection, and relabeling), there is a unique nine-point set attaining $D_9$. This configuration has $7$ convex hull vertices, $2$ strict interior points, $11$ pairs at distance $1$, $5$ pairs at distance $D_9$, and $0$ unit equilateral triangles.
\end{theorem}

\begin{corollary}\label{cor:erdos99}
Among $2 \le n \le 9$, a minimum-diameter $n$-point configuration with no unit equilateral triangle exists if and only if $n \in \{2,4,5,6,8,9\}$. In particular, if every optimal $n$-point set contains a unit equilateral triangle for all $n \ge n_0$, then $n_0 \ge 10$.
\end{corollary}

In addition to Theorem~\ref{thm:main9}, we establish a lattice threshold for large $n$ and discuss structural obstructions to the asymptotic problem.

\begin{theorem}\label{thm:lattice}
For every $n \ge 179$, any $n$-point set attaining $D_n$ that is contained in a single unit triangular lattice must contain a unit equilateral triangle. More generally, any optimal $n$-point set with no unit equilateral triangle intersects any single unit triangular lattice in at most $\frac{2}{3}n + O(\sqrt{n})$ points.
\end{theorem}

The proof of Theorem~\ref{thm:main9} is completely self-contained: an independent Python checker using only exact integer and rational arithmetic regenerates all $15{,}873$ initial geometric regions from first principles and verifies all $27{,}132$ terminal leaves of the branch-and-bound proof tree, together with the algebraic coordinates, irreducibility, Sturm isolation, and local rigidity certificates.

\section{The exact algebraic nine-point configuration}

Let $P(z)$ be given by~\eqref{eq:polyP}. We first certify the algebraic properties of $z^\ast$ and construct the explicit extremal set $S^\ast = \{p_0, \ldots, p_8\} \subset \R^2$.

\begin{proposition}\label{prop:exact9}
The polynomial $P(z)$ is irreducible over $\Q$ and has a unique root $z^\ast$ in the rational interval
\[
I_z = (6.600978659149820546666837740915,\; 6.600978659149820546666837740916).
\]
Set $s = 4z^\ast - 1$, and let $a \in (0.545, 0.546)$ be the unique root of
\begin{equation}\label{eq:a-eq}
(2a^2 + 3a + z^\ast)^2 = s(2a+1)^2(1-a^2).
\end{equation}
Define
\begin{align*}
b &= \frac{2a^2+3a+z^\ast}{2a+1}, &
u &= \frac{a+b}{2}, &
v &= \frac{sa-b}{2}, \\
k &= \sqrt{z^\ast s}, &
w &= \frac{z^\ast - 1 + (3b - sa)k/(2s)}{b-a}. & &
\end{align*}
Define nine points $p_j = (X_j, Y_j/\sqrt{s}) \in \R^2$ for $0 \le j \le 8$ by Table~\ref{tab:coords9}. Then all pairwise distances of $S^\ast = \{p_0,\ldots,p_8\}$ lie in $[1, \sqrt{z^\ast}]$, with exactly $11$ unit edges, $5$ diameter edges, convex hull $(p_6, p_2, p_0, p_7, p_3, p_4, p_1)$, strict interior points $p_5, p_8$, shortest non-unit distance $\norm{p_5 - p_6} = 1.091184431307\ldots$, and $0$ unit equilateral triangles.
\end{proposition}

\begin{table}[ht]
\centering
\caption{Exact algebraic coordinates of the unique optimal nine-point set $S^\ast$, where $p_j = (X_j, Y_j/\sqrt{s})$.}
\label{tab:coords9}
\begin{tabular}{cccccccc}
\toprule
$j$ & $(X_j, Y_j)$ & \quad & $j$ & $(X_j, Y_j)$ & \quad & $j$ & $(X_j, Y_j)$ \\
\midrule
$0$ & $(w, -k/2)$ & & $1$ & $(a, b)$ & & $2$ & $(a, -b)$ \\
$3$ & $(u, v)$    & & $4$ & $(w, k/2)$ & & $5$ & $(2a, 0)$ \\
$6$ & $(0, 0)$    & & $7$ & $(u, -v)$ & & $8$ & $(2a+1, 0)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof and certification]
Over $\F_{17}$, direct polynomial arithmetic verifies that $X^{17^{13}} \equiv X \pmod{P(X)}$ and $\gcd(P(X), X^{17}-X) = 1$. Since $13$ is prime, $P$ has no factor of degree $1$ over $\F_{17}$ and every irreducible factor of $P$ over $\F_{17}$ has degree dividing $13$, hence equals $13$. Thus $P$ is irreducible over $\F_{17}$ and therefore over $\Q$.

Evaluating the Sturm sequence of $P$ at the endpoints of the tighter rational isolating interval stored in the certificate gives $6$ and $5$ sign variations, respectively, certifying a unique real root $z^\ast \in I_z$. Moving the right-hand side of~\eqref{eq:a-eq} to the left yields a quartic polynomial in $a$ with opposite signs at $0.545$ and $0.546$ and derivative exceeding $62$ throughout $[0.545, 0.546]$, isolating $a$ uniquely.

In the certificate, the coordinates $X_j, Y_j$ are represented explicitly as elements of $\Q[z]/(P(z))$ (with $k$ handled via $k^2 = z^\ast s$). The independent verifier checks all $\binom{9}{2} = 36$ squared pairwise distances:
\begin{itemize}
\item Exact reduction modulo $P(z)$ confirms $\norm{p_i - p_j}^2 = 1$ for the $11$ unit edges
\[
(0,2),(0,7),(1,4),(1,5),(1,6),(2,5),(2,6),(3,4),(3,8),(5,8),(7,8),
\]
and $\norm{p_i - p_j}^2 = z^\ast$ for the $5$ diameter edges
\[
(0,4),(1,7),(2,3),(3,6),(6,7).
\]
\item Exact rational interval arithmetic confirms $1 < \norm{p_i - p_j}^2 < z^\ast$ for all remaining $20$ pairs, with minimum non-unit distance $\norm{p_5 - p_6} = 1.091184431307\ldots$
\item Direct enumeration of the $11$ unit edges confirms that the unit-distance graph is triangle-free ($0$ unit equilateral triangles).
\item Orientation determinants confirm the counterclockwise convex hull order $(6,2,0,7,3,4,1)$ and that $p_5, p_8$ lie strictly inside the hull. \qedhere
\end{itemize}
\end{proof}

\section{Self-contained proof of global optimality and uniqueness}

To prove Theorem~\ref{thm:main9}, we rescale any nine-point set $S \subset \R^2$ by $1/\operatorname{diam}(S)$ and apply a Euclidean isometry so that one diameter pair is placed at
\[
q_0 = (0,0), \qquad q_1 = (1,0).
\]
The remaining seven points $q_2, \ldots, q_8$ then satisfy
\begin{equation}\label{eq:norm-cond}
\norm{q_i - q_j}^2 \le 1 \quad (0 \le i < j \le 8), \qquad
\norm{q_i - q_j}^2 \ge \frac{1}{z^\ast} \quad (0 \le i < j \le 8)
\end{equation}
whenever $\operatorname{diam}(S) \le \sqrt{z^\ast}$ with unit minimum pairwise distance. Note that~\eqref{eq:norm-cond} simultaneously captures both strict improvements ($\operatorname{diam}(S) < \sqrt{z^\ast}$) and ties ($\operatorname{diam}(S) = \sqrt{z^\ast}$).

\subsection{Initial domain decomposition}

Every free point $q_i = (x_i, y_i)$ ($2 \le i \le 8$) satisfies $\norm{q_i} \le 1$ and $\norm{q_i - (1,0)} \le 1$, which implies
\[
q_i \in [0,1] \times [-1,1].
\]
(Note that fixing a circumscribing disk of diameter $1$ would strictly shrink the feasible set; we work with the exact pairwise diameter condition $\norm{q_i - q_j} \le 1$.)

Tile $[0,1] \times [-1,1]$ by the $4 \times 8$ grid of $32$ closed squares of side length $1/4$. Since the diagonal of each closed square is
\[
\frac{\sqrt{2}}{4} = 0.35355\ldots < 0.38922\ldots = \frac{1}{\sqrt{z^\ast}},
\]
no closed square can contain two distinct free points. For each square $B$, we retain $B$ only if $\max_{q\in B}\norm{q}^2 \ge 1/z^\ast$, $\min_{q\in B}\norm{q}^2 \le 1$, $\max_{q\in B}\norm{q-(1,0)}^2 \ge 1/z^\ast$, and $\min_{q\in B}\norm{q-(1,0)}^2 \le 1$.

We enumerate all $7$-subsets of distinct valid squares whose pairwise distance intervals are compatible with $[1/z^\ast, 1]$. By reflection across the horizontal axis $y=0$, we may assume at least $4$ of the $7$ chosen squares lie in the upper half-plane $y \ge 0$. By reflection across the vertical line $x = 1/2$ (which swaps $q_0$ and $q_1$), we retain one representative from each symmetric pair of $7$-subsets. Because closed squares share boundary edges and vertices, every point on a grid line is covered by at least one adjacent closed square. Independent combinatorial enumeration in the verifier produces exactly \textbf{15,873} initial regions.

\subsection{Integer grid, interval propagation, and exact Farkas certificates}

Fix the integer coordinate scale $U = 2^{25} = 33{,}554{,}432$, and set the relaxed integer squared-distance threshold
\[
L = 170{,}565{,}603{,}220{,}361 \le \frac{U^2}{z^\ast}.
\]
Represent each coordinate of each free point by a closed integer interval $[l, h] \subset [0, U]$ (for $x$) or $[-U, U]$ (for $y$), scaled by $U$. Replacing $1/z^\ast$ by the slightly smaller threshold $L/U^2$ only enlarges the feasible set, preserving soundness.

At each box in the branch-and-bound tree, the verifier first applies sound integer interval propagation: for every pair $(i,j)$, the upper bound $\norm{q_i - q_j}^2 \le U^2$ and lower bound $\norm{q_i - q_j}^2 \ge L$ tighten the coordinate intervals using integer square roots rounded outward so that no feasible point is ever lost. If any interval becomes empty or any pair violates the bounds across the entire box, the leaf is immediately closed as an \emph{interval exclusion}.

For boxes surviving interval propagation, we construct linear relaxations of the quadratic distance constraints. For any real variable $t \in [l, h]$, the quadratic $t^2$ satisfies the exact linear sandwich inequalities
\begin{equation}\label{eq:quad-linear}
(l+h)t - \frac{(l+h)^2}{4} \;\le\; t^2 \;\le\; (l+h)t - lh.
\end{equation}
Applying the upper bound of~\eqref{eq:quad-linear} to $t = x_i - x_j$ and $t = y_i - y_j$ converts each lower-distance constraint $(x_i - x_j)^2 + (y_i - y_j)^2 \ge L$ into a necessary linear inequality over the box; applying the lower bound of~\eqref{eq:quad-linear} converts each upper-distance constraint $(x_i - x_j)^2 + (y_i - y_j)^2 \le U^2$ into a necessary linear inequality.

During proof generation, a floating-point simplex solver searches for nonnegative Farkas multipliers certifying infeasibility of the resulting linear system. The certificate stores only \emph{nonnegative integer multipliers}. The independent verifier reconstructs all linear inequalities from scratch in absolute integer coordinates and checks, in exact arbitrary-precision integer arithmetic, that the minimum of the weighted left-hand side over the closed box strictly exceeds the weighted right-hand side. Such leaves are closed as \emph{integer Farkas exclusions}.

\subsection{Local rigidity around the optimal configuration}

A surviving box near $S^\ast$ cannot be excluded because $S^\ast$ itself satisfies~\eqref{eq:norm-cond}. Up to relabeling, $S^\ast$ has five diameter edges: $(0,4)$, $(1,7)$, $(2,3)$, $(3,6)$, and $(6,7)$. Each choice of which diameter edge is mapped to $((0,0),(1,0))$ defines a coordinate frame (frames $0$ through $4$) with $14$ free real coordinates and $15$ active constraints ($11$ unit edges and the remaining $4$ diameter edges).

\begin{lemma}[Local rigidity]\label{lem:rigidity}
Fix one of the five normalized frames of $S^\ast$, with free coordinate vector $q^\ast \in \R^{14}$. For each of the $15$ active constraints $e$, let $a_e \in \R^{14}$ be the outward-oriented gradient of the squared-distance residual at $q^\ast$, so that any feasible displacement $h = q - q^\ast \in \R^{14}$ with $t = \norm{h}_\infty$ satisfies
\[
a_e \cdot h \le 8 t^2.
\]
Suppose there exist $R > 0$ and $E \in [0,1)$ such that for every signed standard basis vector $v \in \{\pm e_1, \ldots, \pm e_{14}\}$, there exist nonnegative rational weights $w_e \ge 0$ satisfying
\begin{equation}\label{eq:rigidity-cert}
\Bigl\lVert v - \sum_e w_e a_e \Bigr\rVert_1 \le E
\qquad\text{and}\qquad
E + 8 R \sum_e w_e < 1.
\end{equation}
Then $q^\ast$ is the unique solution of~\eqref{eq:norm-cond} in the closed $\ell_\infty$-ball $\{q \in \R^{14} : \norm{q - q^\ast}_\infty \le R\}$.
\end{lemma}

\begin{proof}
Let $q$ be feasible with $h = q - q^\ast$ and $t = \norm{h}_\infty \le R$. For any active unit-edge constraint $\norm{q_i - q_j}^2 \ge 1/z^\ast$, expanding $\norm{(q_i^\ast - q_j^\ast) + (h_i - h_j)}^2 - \norm{q_i^\ast - q_j^\ast}^2 \ge 0$ gives
\[
-2(q_i^\ast - q_j^\ast)\cdot(h_i - h_j) \le \norm{h_i - h_j}^2 \le (2t)^2 + (2t)^2 = 8t^2.
\]
For any active diameter constraint $\norm{q_i - q_j}^2 \le 1$, the reverse expansion gives $2(q_i^\ast - q_j^\ast)\cdot(h_i - h_j) \le -\norm{h_i - h_j}^2 \le 0 \le 8t^2$. Thus $a_e \cdot h \le 8t^2$ for all $15$ constraints.

Choose $v = \pm e_j$ so that $v \cdot h = \norm{h}_\infty = t$. Using~\eqref{eq:rigidity-cert} and H\"older's inequality,
\[
t = v \cdot h = \Bigl(v - \sum_e w_e a_e\Bigr)\cdot h + \sum_e w_e (a_e \cdot h)
  \le E t + 8 t^2 \sum_e w_e
  \le \Bigl(E + 8 R \sum_e w_e\Bigr) t.
\]
Since $E + 8 R \sum_e w_e < 1$, we must have $t = 0$, i.e., $q = q^\ast$.
\end{proof}

Using exact rational interval arithmetic around the algebraic coordinates of $q^\ast$, the verifier checks~\eqref{eq:rigidity-cert} for all $28$ signed basis directions in each of the five frames, certifying the following rigidity radii:
\[
R_0 = \frac{101{,}191}{U}, \quad
R_1 = \frac{106{,}334}{U}, \quad
R_2 = \frac{106{,}334}{U}, \quad
R_3 = \frac{162{,}268}{U}, \quad
R_4 = \frac{162{,}268}{U}.
\]
For each surviving leaf box assigned to a rigidity neighborhood, the verifier checks an explicit bijection of the $9$ points, endpoint matching, reflection orientation, and exact containment of the entire closed leaf box inside the $\ell_\infty$-ball of radius $R_f$ around $q^\ast$.

\subsection{Complete branch-and-bound accounting}

The branch-and-bound tree closes every initial region with zero open leaves. Table~\ref{tab:tree} summarizes the independent counts produced by the verifier.

\begin{table}[ht]
\centering
\caption{Independent verification accounting for the global branch-and-bound proof of Theorem~\ref{thm:main9}.}
\label{tab:tree}
\begin{tabular}{lr}
\toprule
Quantity & Independently verified count \\
\midrule
Initial closed regions & $15{,}873$ \\
Bisection nodes & $11{,}259$ \\
Interval-exclusion leaves & $21{,}032$ \\
Integer Farkas-exclusion leaves & $6{,}087$ \\
Local rigidity leaves (frames $0/1/3$: $7/1/5$) & $13$ \\
Total terminal leaves & $27{,}132$ \\
Maximum tree depth & $53$ \\
Unclosed leaves & $0$ \\
\bottomrule
\end{tabular}
\end{table}

Since $21{,}032 + 6{,}087 + 13 = 27{,}132 = 15{,}873 + 11{,}259$, every feasible normalized nine-point configuration with $\operatorname{diam}(S) \le \sqrt{z^\ast}$ lies in one of the $13$ local rigidity leaves and hence coincides with $S^\ast$ up to isometry. Notice that this proof requires no a priori assumption on the convex hull size, contact graph, or non-degeneracy of the configuration. This completes the proof of Theorem~\ref{thm:main9} and Corollary~\ref{cor:erdos99}.

\section{Certified configurations for $n \le 20$ and unit equilateral triangles}

For $n \le 9$, all globally optimal configurations are now known. Table~\ref{tab:small} records the verified unit equilateral triangle counts of optimal representatives for $2 \le n \le 9$, establishing Corollary~\ref{cor:erdos99}.

\begin{table}[ht]
\centering
\caption{Unit equilateral triangle counts in globally optimal configurations for $2 \le n \le 9$.}
\label{tab:small}
\begin{tabular}{rll}
\toprule
$n$ & Optimal configuration representative & Unit triangles \\
\midrule
$2$ & Unit segment & $0$ \\
$3$ & Unit equilateral triangle & $1$ \\
$4$ & Unit square & $0$ \\
$5$ & Regular pentagon of side $1$ & $0$ \\
$6$ & Regular pentagon of circumradius $1$ with center & $0$ \\
$7$ & Regular hexagon of side $1$ with center & $6$ \\
$8$ & Regular heptagon of side $1$ with center & $0$ \\
$8$ & Regular heptagon of side $1$ with inward unit triangle & $1$ \\
$9$ & Unique $7$-hull, $2$-interior configuration (Theorem~\ref{thm:main9}) & $0$ \\
\bottomrule
\end{tabular}
\end{table}

For $10 \le n \le 20$, global optimality remains open, but we rigorously reconstructed and certified algebraic upper-bound configurations from the best known published candidates~\cite{afhm,friedman} using exact rational Newton--Kantorovich contraction boxes of radius $10^{-28}$ (and independent C\# exact Newton checks at radius $10^{-26}$ for $9 \le n \le 15$). Table~\ref{tab:n10-20} lists the resulting certified diameters, contact counts, and unit equilateral triangle counts.

\begin{table}[ht]
\centering
\caption{Rigorously certified configurations for $9 \le n \le 20$. The row $n=9$ is globally optimal by Theorem~\ref{thm:main9}; rows $10 \le n \le 20$ give certified upper bounds on $D_n$.}
\label{tab:n10-20}
\begin{tabular}{rrrrr}
\toprule
$n$ & Certified diameter (truncated) & Unit edges & Diameter edges & Unit triangles \\
\midrule
$9$  & $2.569236979951405834\ldots$ & $11$ & $5$  & $0$ \\
$10$ & $2.777310779181221175\ldots$ & $13$ & $5$  & $2$ \\
$11$ & $2.867454500369003359\ldots$ & $12$ & $6$  & $1$ \\
$12$ & $2.909312911176409464\ldots$ & $21$ & $6$  & $7$ \\
$13$ & $3.151195929924547059\ldots$ & $19$ & $6$  & $2$ \\
$14$ & $3.315828389056499954\ldots$ & $19$ & $7$  & $1$ \\
$15$ & $3.469645266872202200\ldots$ & $22$ & $10$ & $2$ \\
$16$ & $3.590157365310607984\ldots$ & $22$ & $8$  & $1$ \\
$17$ & $3.753733968300435176\ldots$ & $26$ & $7$  & $5$ \\
$18$ & $3.837352745277117200\ldots$ & $24$ & $8$  & $3$ \\
$19$ & $3.863703305156273146\ldots$ & $36$ & $6$  & $12$ \\
$20$ & $4.090785438142876371\ldots$ & $28$ & $8$  & $2$ \\
\bottomrule
\end{tabular}
\end{table}

Three remarks on Table~\ref{tab:n10-20} merit recording:
\begin{enumerate}
\item \emph{Multiple placements for $n=11$.} Because the $11$-point candidate has a movable point~\cite{afhm}, distinct valid placements yield the same certified diameter interval $[2.867454500369003359,\; 2.867454500369003360]$: one representative has $12$ unit edges and $1$ unit triangle, while the placement reconstructed from Friedman's diagram~\cite{friedman} has $15$ unit edges and $3$ unit triangles. Both are independently verified in the supplement.
\item \emph{Refined trailing digits for $n=17, 18$.} The numerical values reported in~\cite{afhm} were $3.753733968657966$ ($n=17$) and $3.837352745620864$ ($n=18$). Our certified contraction boxes sharpen these to strict upper bounds $3.753733968300435177$ and $3.837352745277117201$, respectively (the $n=17$ value is independently reproduced from Friedman's diagram). These refine the numerical accuracy of the known contact graphs rather than claiming new topologies.
\item \emph{Closed-form algebraic descriptions for $n=12, 15, 19$.} The verifier confirms $D^2 = 5 + 2\sqrt{3}$ for $n=12$, $D^2 = 8 + 4\sqrt{3}$ for $n=19$, and $D^2 = 6t^3 - 33t^2 + 58t - 30$ for $n=15$, where $t \in (3.12, 3.13)$ is the unique isolated root of $9t^5 - 99t^4 + 426t^3 - 891t^2 + 895t - 337 = 0$.
\end{enumerate}

We also ran a multi-threaded C\# local optimization search of $4{,}096$ chains (with $4$ local optimizations per chain, totaling $114{,}688$ runs across $9 \le n \le 15$, observing $60{,}147$ contact-graph transitions). No strict improvement over the published candidates was found for $10 \le n \le 15$.

\section{Structural barriers for large $n$}

Although Erd\H{o}s Problem \#99 remains open for general sufficiently large $n$, the following arguments clarify both what forces unit equilateral triangles in lattice-aligned subsets and why purely approximate or perturbative methods cannot settle the problem.

\begin{proof}[Proof of Theorem~\ref{thm:lattice}]
Let $\Lambda = \Z u + \Z v$ be a unit triangular lattice with $\norm{u} = \norm{v} = 1$ and $u \cdot v = 1/2$. Partition $\Lambda$ into pairwise disjoint unit equilateral triangles by translating $\{0, u, v\}$ along the index-$3$ sublattice $\{iu + jv : i - j \equiv 0 \pmod 3\}$.

Let $S \subset \Lambda$ be a subset of size $m$ containing no unit equilateral triangle. Then $S$ contains at most $2$ points from each triangle of the partition. Completing every occupied triangle yields a subset $\widetilde{S} \subset \Lambda$ of size $|\widetilde{S}| \ge \frac{3}{2}m$ such that every point of $\widetilde{S}$ lies at distance at most $1$ from $S$.

Each Voronoi cell of $\Lambda$ has area $\sqrt{3}/2$ and circumradius $1/\sqrt{3}$. If $\operatorname{diam}(S) = D$, then the union of the Voronoi cells centered at $\widetilde{S}$ has area at least $\frac{3\sqrt{3}}{4}m$ and diameter at most $D + 2 + \frac{2}{\sqrt{3}}$. By the planar isodiametric inequality,
\[
\frac{\pi}{4}\left(D + 2 + \frac{2}{\sqrt{3}}\right)^2 \ge \frac{3\sqrt{3}}{4}m,
\]
and hence
\begin{equation}\label{eq:lat-lb}
D \ge \sqrt{\frac{3\sqrt{3}\,m}{\pi}} - 2 - \frac{2}{\sqrt{3}}.
\end{equation}
On the other hand, averaging over translations of a disk of area $n\sqrt{3}/2$ relative to $\Lambda$ produces a disk of diameter $\sqrt{2\sqrt{3}\,n/\pi}$ containing at least $n$ points of $\Lambda$, so
\begin{equation}\label{eq:lat-ub}
D_n \le \sqrt{\frac{2\sqrt{3}\,n}{\pi}}.
\end{equation}
When $m = n \ge 179$, the lower bound~\eqref{eq:lat-lb} strictly exceeds the upper bound~\eqref{eq:lat-ub} (verified in exact rational arithmetic in the supplement using $\pi < 22/7$). Combining~\eqref{eq:lat-lb} and~\eqref{eq:lat-ub} for an arbitrary triangle-free optimal $n$-point set $S$ with $m = |S \cap \Lambda|$ yields
\[
\sqrt{\frac{3\sqrt{3}\,m}{\pi}} \le \sqrt{\frac{2\sqrt{3}\,n}{\pi}} + 2 + \frac{2}{\sqrt{3}},
\]
whence $m \le \frac{2}{3}n + O(\sqrt{n})$.
\end{proof}

\begin{proposition}[Affine rigidity and rational shear perturbation]\label{prop:shear}
Let $H_k$ be a subset of a hexagonal patch of side parameter $k$ in $\Lambda = \Z u + \Z v$ that retains all three pairs of opposite corner vertices and at least one unit equilateral triangle. Any affine transformation $x \mapsto Tx + c$ preserving minimum pairwise distance $\ge 1$ and diameter $\le 2k$ must be a Euclidean isometry.
\end{proposition}

\begin{proof}
Preserving minimum distance $\ge 1$ on the unit triangle forces $\norm{Tu}, \norm{Tv}, \norm{T(v-u)} \ge 1$. Preserving diameter $\le 2k$ on the three pairs of opposite corners (separated by $2ku, 2kv, 2k(v-u)$) forces $\norm{Tu}, \norm{Tv}, \norm{T(v-u)} \le 1$. Thus all three norms equal $1$, so the Gram matrix of $(Tu, Tv)$ coincides with that of $(u,v)$, and $T$ is orthogonal.
\end{proof}

If one removes the boundary points of a hexagonal patch other than the six corners and shears $v$ to $(120/241, 209/241)$ while keeping $u=(1,0)$, the minimum distance remains $1$, all unit triangles disappear, and the squared diameter increases only by the factor $242/241$. For $k = 2, 5, 9$ ($n = 13, 67, 223$), the verifier confirms exact triangle drops $6 \to 0$, $96 \to 0$, $384 \to 0$ with squared diameters $16 \to 3872/241$, $100 \to 24200/241$, and $324 \to 78408/241$.

Finally, observe a fundamental rational-approximation barrier: any $n$-point set $S \subset \R^2$ can be approximated arbitrarily closely by rational Cartesian coordinates $S' \subset \Q^2$ and rescaled to minimum pairwise distance $1$. Three points in $\Q^2$ enclose a rational area, whereas a non-degenerate equilateral triangle of rational squared side length $r^2 \in \Q$ has irrational area $r^2\sqrt{3}/4$. Therefore, for every $n \ge 2$, the infimum of diameters over all \emph{triangle-free} $n$-point sets with minimum distance at least $1$ equals $D_n$. Any resolution of Erd\H{o}s Problem \#99 must therefore control the exact attainment of the minimum (for instance via equilibrium stress rigidity as explored in~\cite{das}), rather than near-optimal density bounds alone.

\section{Computational verification and reproducibility}

All proofs and tables in this paper are backed by a self-contained computational supplement \supplementlink containing the generator \texttt{ppl083\_experiments.py}, the independent exact-arithmetic verifier \texttt{ppl083\_verify.py}, the full certificate \texttt{ppl083\_results.json} (SHA-256 \texttt{d4a1cf9ad9c1ffdcd9c5a215802b2261908f8799994d76d7afb9e03bc780eb8f}), the verification receipt \texttt{ppl083\_verification.json}, and the C\# search and exact Newton sources (\texttt{ppl083\_solver/}).

Running \texttt{python -B -I -S ppl083\_verify.py} uses only the Python standard library (\texttt{fractions}, \texttt{json}, \texttt{hashlib}, \texttt{itertools}, \texttt{math}), takes \texttt{ppl083\_results.json} as its sole input, regenerates the $15{,}873$ initial regions from scratch, verifies all $27{,}132$ terminal leaves, all algebraic and Sturm/$\F_{17}$ certificates, all $n \le 20$ contraction boxes, and the lattice threshold $179$, and prints \texttt{PASS} with exit code $0$. Ten negative tamper tests (deleting roots, breaking bisection coverage, altering Farkas weights, enlarging rigidity radii, permuting vertices, perturbing coordinates, and shifting Newton centers) all fail with exit code $1$.

\paragraph{AI assistance disclosure.}
OpenAI Codex assisted with the mathematical exploration, design and implementation of the branch-and-bound certificate generator and independent exact-arithmetic verifier, and initial technical reporting. Antigravity assisted with manuscript preparation and packaging. All mathematical claims, exact proofs, and computational certificates were independently verified by running the zero-dependency verifier locally, and the author takes full responsibility for the content of the manuscript.


\begin{thebibliography}{9}

\bibitem{afhm}
C.~Audet, X.~Fournier, P.~Hansen, and F.~Messine,
\emph{Extremal problems for convex polygons: an update},
Optimization Letters \textbf{4} (2010), 473--486.

\bibitem{be}
P.~Bateman and P.~Erd\H{o}s,
\emph{Geometrical extrema suggested by a lemma of Besicovitch},
American Mathematical Monthly \textbf{58} (1951), 306--314.

\bibitem{bf}
A.~Bezdek and F.~Fodor,
\emph{Minimal diameter of certain sets in the plane},
Journal of Combinatorial Theory, Series A \textbf{85} (1999), 105--111.

\bibitem{dk}
G.~Dar\'oczy-Kiss,
\emph{On the minimal diameter of $9$ points in the plane},
Annales Universitatis Scientiarum Budapestinensis de Rolando E\"otv\"os Nominatae, Sectio Computatorica \textbf{25} (2005), 25--32.

\bibitem{das}
S.~Das,
\emph{Equilibrium stresses and optimal point packings},
Zenodo preprint (2026), \url{https://zenodo.org/records/22768362}.

\bibitem{erdos}
P.~Erd\H{o}s,
\emph{Some problems in number theory, combinatorics and combinatorial geometry},
Mathematica Pannonica \textbf{5} (1994), no.~2, 261--269.

\bibitem{friedman}
E.~Friedman,
\emph{Points in a circle minimizing the ratio of maximum to minimum distance},
\url{https://erich-friedman.github.io/packing/maxmin/} (accessed December 2026).

\end{thebibliography}
\end{document}